\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=0.95in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{^{\top}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Adj}{\operatorname{Adj}}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\bB}{\mathsf B}
\newcommand{\cC}{\mathcal C}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\title[Same local statistics, different entropy]{Gibbs measures with the same local statistics\\ and different entropy per site}
\author{Chris Ozols}
\date{December 31, 2026}
\subjclass[2020]{82B20 (primary), 60K35, 94B05, 37A35 (secondary)}
\keywords{Gibbs measure, entropy per site, local convergence, decay of correlations, parity checks, tensor product of complexes}

\begin{document}

\begin{abstract}
Can two large spin systems agree on every local measurement at a fixed positive temperature, with exponentially decaying correlations, and still have different entropies per site? We prove a conversion theorem that reduces this to a question about linear equations. The input is a pair of growing finite networks with the same sites and the same labeled permutations, whose sites carry visible types from a finite set, and one finite-range linear parity rule over $\mathbb F_2$. We assume that all local patterns of types have asymptotically the same frequencies in the two networks, and that the dimensions of the solution spaces of the rule, divided by the number of sites, differ by $\kappa+o(1)$ with $\kappa>0$. From it we construct a second pair of this kind, with the same normalized difference at every index of the sequence, and a finite $J>0$ such that the Gibbs measures at temperature one with energy $J$ for each site whose rule is broken have the following properties. For each fixed finite list of walks, the joint laws of the local pattern and the spins seen from a uniformly chosen site approach each other in total variation. Covariances of bounded observables on boundedly many sites decay exponentially with the distance inside each large finite system. The differences of the entropies per site and of the logarithms of the partition functions per site tend to $\kappa\log2$. The existence of an input with $\kappa>0$ is a hypothesis. We show that it follows from a theorem in a preprint of Yoshida, which uses a preprint of Li, Li, Han and Liu. The unconditional conclusion rests on these two preprints, which have not been refereed. The constructed networks branch strongly, unlike crystals, and need not be connected, and we do not consider perturbations of the interaction. The theorems and Proposition~3 have been proved in Lean~4. The question and the proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Suppose that a large sample can be examined only locally. We pick a site at random and record the arrangement of the sites and spins within a fixed distance. Do the statistics of such records determine the entropy per site?

There is a reason to expect trouble. The derivative of the logarithm of the partition function with respect to a coupling is the mean of a sum of local quantities. So local measurements determine how free energy and entropy change along a path of couplings, but they do not see an additive constant. There is also a reason to expect that nothing goes wrong at positive temperature when correlations decay fast. Austin and Podder~\cite[Theorem~1.1]{AP18} consider Gibbs measures on finite graphs that converge locally to a regular tree. Under strong spatial mixing, which controls the influence of all boundary conditions and external fields, the local limit of the measures determines the limit of the entropy per site. We show that exponential decay of covariances inside the finite systems is not enough for such a conclusion, provided that a recent theorem on ranks of sparse matrices is correct. The two systems have the same spins, the same finite-range energy rule and the same temperature.

\subsection*{The model}
All vector spaces are over the field $\F$ with two elements, and logarithms are natural. A \emph{paired parity system} $X$ consists of the following data.
\begin{itemize}
\item A finite set $S$ of names, a finite set $\Theta$ of types, integers $a,b\ge0$, finitely many words $w_1,\dots,w_p$ in the letters $s$ and $s^{-1}$ with $s\in S$, and for each type $\theta$ a linear map $\rho_\theta\colon(\F^a)^p\to\F^b$.
\item For every $n\in\N$ a finite nonempty set $V_n$ of sites, a permutation of $V_n$ for each name, and two maps $\tau_n^0,\tau_n^1\colon V_n\to\Theta$.
\end{itemize}
The data in the first item depend neither on $n$ nor on the side $i\in\{0,1\}$. The two sides have the same sites and the same permutations, and only the types differ. The types are visible: they are part of what a local observer sees, and the energy depends on them.

For $v\in V_n$ and a word $w$ let $vw$ be the site that is reached from $v$ by following the letters of $w$ from left to right, where $s^{-1}$ acts by the inverse permutation. Let $\dist(u,v)$ be the length of a shortest word that leads from $u$ to $v$, or $\infty$ if there is none. For sets $A,A'$ of sites let $\dist(A,A')$ be the minimum of $\dist(u,v)$ over all $u\in A$ and $v\in A'$, or $\infty$ if one of the sets is empty. Let $\bB_r(A)$ be the set of sites at distance at most $r$ from a set $A$. A ball is a set $\bB_r(v)=\bB_r(\{v\})$. With $\Delta=2|S|+1$ we have $|\bB_r(A)|\le|A|\Delta^r$.

The spin at a site is a vector in $\F^a$. A configuration is an element $x$ of $(\F^a)^{V_n}$. The parity rule is the linear map
\begin{equation}\label{eq:D}
D_n^i\colon(\F^a)^{V_n}\to(\F^b)^{V_n},\qquad (D_n^ix)(v)=\rho_{\tau_n^i(v)}\bigl(x(vw_1),\dots,x(vw_p)\bigr).
\end{equation}
For $y\in(\F^b)^{V_n}$ let $\supp y$ be the set of sites with $y(v)\ne0$. The rule is broken at the sites in $\supp D_n^ix$. For $J>0$ the Gibbs measure at temperature one is
\begin{equation}\label{eq:gibbs}
\mu_n^i(x)=\frac1{Z_n^i(J)}\,e^{-J|\supp D_n^ix|},\qquad Z_n^i(J)=\sum_xe^{-J|\supp D_n^ix|}.
\end{equation}
So the energy has finite range, and the penalty $J$ is charged once for each site whose rule is broken, however many of its $b$ components are nonzero. Let $\Ent(\mu_n^i)=-\sum_x\mu_n^i(x)\log\mu_n^i(x)$ be the entropy, and let
\begin{equation}\label{eq:gap}
g_n(X)=\frac{\dim\ker D_n^0-\dim\ker D_n^1}{|V_n|}.
\end{equation}

Let $u_1,\dots,u_m$ be a list of words. The \emph{pattern} at $v$ for this list records the types of the sites $vu_1,\dots,vu_m$ and which of these sites coincide. We say that $X$ is \emph{matching} if for every fixed finite list of words the laws of the patterns on the two sides, at a uniformly chosen $v\in V_n$, have a total variation distance that tends to $0$ as $n\to\infty$. An \emph{observable on $A\subseteq V_n$} is a function of configurations with values in $[-1,1]$ that depends only on the spins in $A$.

\subsection*{Results}
For a paired parity system and $J>0$ we consider the following three statements.
\begin{enumerate}
\item[(a)] For every fixed list $u_1,\dots,u_m$ of words, let $v\in V_n$ be uniform and let $x$ have the law $\mu_n^i$, independently of $v$. The joint laws, for $i=0$ and $i=1$, of the pattern at $v$ and the spins $x(vu_1),\dots,x(vu_m)$ have a total variation distance that tends to $0$ as $n\to\infty$.
\item[(b)] There is a constant $c>0$, and for every $m$ there are constants $C_m$ and $n_m$, such that for $n\ge n_m$, $i\in\{0,1\}$, sets $A,A'\subseteq V_n$ with at most $m$ elements and observables $f$ on $A$ and $f'$ on $A'$
\[
|\Cov(f,f')|\le C_m\,e^{-c\dist(A,A')},
\]
where the covariance is taken with respect to $\mu_n^i$. If no word leads from $A$ to $A'$, the covariance is $0$.
\item[(c)] As $n\to\infty$,
\[
\frac{\log Z_n^0(J)-\log Z_n^1(J)}{|V_n|}\longrightarrow\kappa\log2\qquad\text{and}\qquad\frac{\Ent(\mu_n^0)-\Ent(\mu_n^1)}{|V_n|}\longrightarrow\kappa\log2 .
\]
\end{enumerate}

\begin{theorem}\label{thm:main}
Let $X$ be a matching paired parity system such that $|V_n|\to\infty$ and $g_n(X)\to\kappa$ with $\kappa>0$. Then there are a paired parity system $Y$ and a number $J>0$ such that the number of sites of $Y$ tends to infinity, $Y$ is matching, $g_n(Y)=g_n(X)$ for every $n$, and {\rm(a)}, {\rm(b)} and {\rm(c)} hold for $Y$ and $J$. Moreover, $Y$ can be chosen to satisfy the conditions {\rm(L1)} and {\rm(L2)} below.
\end{theorem}

The number of sites of $Y$ at the index $n$ is not that of $X$. Our construction adds exponentially many sites, and $Y$ has $|V_n|\,2^{20|V_n|+28}$ of them. The hypothesis says nothing about positive temperature. It is easy to see, from~\eqref{eq:Z} below, that a difference in the numbers of solutions gives different entropies at low temperature. The difficulty is (a): at positive temperature some rules are broken, and the statistics of the broken rules could reveal the side. Two conditions on the rule exclude this.
\begin{enumerate}
\item[(L1)] There are integers $R\ge0$ and $K\ge1$ and numbers $r_n\in\N$ with $r_n\to\infty$ such that for all large $n$ any two sites at finite distance have distance at most $Kr_n$, and the following holds for $i\in\{0,1\}$. If $y\in(\F^b)^{V_n}$ is supported in a ball of radius $r_n$, and if for every site $v$ there is an $x$ with $D_n^ix=y$ on $\bB_R(v)$, then $y\in\im D_n^i$.
\item[(L2)] For every $m$ there is an $L$ such that for all large $n$, $i\in\{0,1\}$, $A\subseteq V_n$ with $|A|\le m$ and configurations $x$ with $D_n^ix=0$ on $\bB_L(A)$ there is a $z\in\ker D_n^i$ with $z=x$ on $A$.
\end{enumerate}

\begin{theorem}\label{thm:thermal}
Let $X$ be a matching paired parity system such that $|V_n|\to\infty$ and $g_n(X)\to\kappa$ with $\kappa\in\mathbb R$. If $X$ satisfies {\rm(L1)} and {\rm(L2)}, then there is a number $J>0$ such that {\rm(a)}, {\rm(b)} and {\rm(c)} hold for $X$ and $J$.
\end{theorem}

The input of Theorem~\ref{thm:main} is a hypothesis of that theorem. The following proposition obtains it from a statement in the literature. A sequence of finite graphs of bounded degree whose number of vertices tends to infinity converges locally (in the sense of Benjamini and Schramm) if for every $r$ the law of the isomorphism class of the rooted ball of radius $r$ around a uniformly chosen vertex converges.

\begin{proposition}\label{prop:input}
Let $G_n^0$ and $G_n^1$ be finite simple graphs of maximum degree at most three, with $|V(G_n^0)|=|V(G_n^1)|\to\infty$ and with the same local limit. Suppose that the ranks over $\F$ of their adjacency matrices $\Adj(G_n^i)$, divided by $|V(G_n^i)|$, tend to numbers $a_i$ with $a_0<a_1$. Then there is a matching paired parity system $X$ with $a=b=1$ such that $|V_n|\to\infty$ and $g_n(X)\to\kappa=\frac12(a_1-a_0)$.
\end{proposition}

Such graphs exist by Theorem~1.1 of Yoshida's preprint~\cite{Yos26}. Its proof uses the codes of Li, Li, Han and Liu~\cite[Theorem~3.11 and Section~3.4]{LLHL26}. Neither preprint has been refereed, the public record of~\cite{Yos26} says that no part of it has been checked and understood by a human, and we have not checked these proofs. If Yoshida's theorem is correct, then by Proposition~\ref{prop:input} and Theorem~\ref{thm:main} there are pairs of spin systems with (a), (b) and~(c) and $\kappa>0$. For them a spin consists of $53$ bits, see~\eqref{eq:slots}.

\subsection*{Limits of the result}
``The same local statistics'' is meant as in~(a): for each fixed list of words, at a uniformly chosen site, as $n\to\infty$. Individual sites can behave differently on the two sides. The networks of $Y$ contain large graphs with nearly two edges per vertex and no short cycles, so they branch strongly, and we say nothing about crystals such as $\mathbb Z^d$. We do not claim that the networks are connected or expanding, that their local limit is a Cayley graph, that the interaction can be reduced to nearest neighbors, or that the types can be removed. We do not claim that (a), (b) and (c) survive perturbations of the interaction, and we prove no analyticity. The decay in~(b) is a statement about each finite system, and we do not claim it for a limit in which the root is random. The proof needs a large penalty $J$, that is, low temperature.

\subsection*{Related work}
\emph{Local data that determine the entropy.} Besides~\cite{AP18}, Brice\~no~\cite[Corollary~9.5]{Bri21} shows, under strong spatial mixing and a condition on the support, that pressure and entropy do not depend on the sofic approximation of the group. Grigorchuk and Stepin~\cite[Theorem~1]{GS84} consider the finite quotients of a finitely generated residually finite group. They prove convergence of the entropy per site along the directed net of these quotients for finite-range interactions with a unique Gibbs measure. For models that count weighted graph homomorphisms, with sufficiently weak pair interactions, local convergence of graphs of bounded degree implies convergence of the logarithms of the partition functions per site, by Borgs, Chayes, Kahn and Lov\'asz~\cite[Theorem~3.1]{BCKL13}.

\emph{Local data that do not.} The antiferromagnetic Ising model on random regular graphs and on random bipartite regular graphs shows that graphs with the same local limit can have different free energies per site at positive temperature. Montanari and Ren~\cite[Proposition~3.4]{MR26} give a proof and call the construction well known. The proposition does not treat the local laws of the spins. That the number of ground states of an Ising model with many-body interactions and positive couplings is given by the rank of a binary matrix is classical~\cite{Weg71}, \cite[Section~4.1]{Weg14}. Jiang, Dumer, Kovalev and Pryadko~\cite[(24) and Theorem~2]{JDKP19} consider certain pairs of weakly dual matrices $G$ and $H$. Let $H^*$ be the exact dual of $H$ that arises from $G$ by adding one row for each element of a basis of the homology group, as specified after~(24) there. The logarithms of the partition functions per bond of the Ising models with the matrices $H^*$ and $G$ then differ in the limit, in a range of high temperatures, by $\log2$ times the limit of a normalized homology rank.

\emph{Exact rules.} Yoshida~\cite[Corollary~1.2]{Yos26} also shows that one parity rule, applied to independent bits on the two graph sequences, has different output entropies per vertex. Airey, Bowen and Lin~\cite{ABL22} construct a topological system with two different positive sofic entropies, and Shriver~\cite[pp.~3--4]{Shr25} called it open whether a measure can have different finite sofic entropies. Blanchi's preprint~\cite{Bla26} constructs an action whose sofic measure entropy takes every nonnegative value as the finite approximation changes. That entropy counts approximate models of an infinite process, while we ask about Gibbs measures of finite systems at positive temperature. By its own statement, no human has reviewed the mathematics in~\cite{Bla26}.

\section{Proof of Theorem~\ref{thm:thermal}}\label{sec:thermal}

We fix $X$ as in the theorem and often drop the indices $n$ and $i$, so $V=V_n$ and $D=D_n^i$. For $U\subseteq V$ and $t\ge0$ let $\mu_{U,t}$ be the probability measure on configurations that is proportional to $\exp(-t|U\cap\supp Dx|)$. So $\mu_{V,J}$ is the Gibbs measure~\eqref{eq:gibbs}.

\begin{lemma}\label{lem:rare}
Let $I\subseteq U\subseteq V$ and $t\ge0$. Then $\mu_{U,t}(I\subseteq\supp Dx)\le(2^be^{-t})^{|I|}$. If $x$ and $x'$ are independent with laws $\mu_{V,t}$ and $\mu_{U,t}$, then
\[
\PP\bigl(I\subseteq\supp D(x+x')\bigr)\le(2^{b+1}e^{-t})^{|I|}.
\]
\end{lemma}

\begin{proof}
Let $\omega(x)=\exp(-t|(U\setminus I)\cap\supp Dx|)$. This is the product of the numbers $e^{-t}+(1-e^{-t})\mathbf 1[Dx(v)=0]$ over $v\in U\setminus I$. We expand the product and see that $\omega$ is a combination, with nonnegative coefficients, of indicator functions of linear subspaces. Let $W=\{x:Dx=0\text{ on }I\}$. For every subspace $W'$ and every coset $x_0+W$ the set $W'\cap(x_0+W)$ is empty or has $|W'\cap W|$ elements. So the sum of $\omega$ over a coset of $W$ is at most the sum over $W$. There are at most $2^{b|I|}$ cosets, hence $\sum_x\omega(x)\le2^{b|I|}\sum_{x\in W}\omega(x)$. The weight $\exp(-t|U\cap\supp Dx|)$ is $\omega(x)$ on $W$ and $e^{-t|I|}\omega(x)$ if $I\subseteq\supp Dx$. This gives the first claim. If $I\subseteq\supp D(x+x')$, then there is a set $I_1\subseteq I$ with $I_1\subseteq\supp Dx$ and $I\setminus I_1\subseteq\supp Dx'$. The second claim follows by summing over the $2^{|I|}$ sets $I_1$.
\end{proof}

Let $R$, $K$ and $r_n$ be as in~(L1), let $l\ge1$ be an upper bound for the lengths of $w_1,\dots,w_p$, and put
\begin{equation}\label{eq:J}
h=2R+1,\qquad J=1+\log\bigl(2^{b+1}\Delta^h\bigr).
\end{equation}
Then $\Delta^h2^{b+1}e^{-t}\le e^{-1}$ for all $t\ge J$.

The next lemma exchanges parts of two independent copies. A similar exchange is used by Yin, Li, Khemani and Rakovszky~\cite[Lemma~9.2]{YLKR26}, who prove decay of correlations for perturbed quantum codes with it~\cite[Theorem~9.1]{YLKR26}.

\begin{lemma}[Exchange]\label{lem:switch}
Let $m\ge0$, let $L$ be the number from {\rm(L2)} for sets of at most $2m$ sites, and let $\lambda=L+l$. The following holds for all large $n$, both sides and all $t\ge J$. Let $A,A'\subseteq V$ have at most $m$ elements, let $k\ge1$ with $hk\le r_n$ and $\dist(A,A')>2\lambda+hk$, and let $\bB_{L+hk}(A)\subseteq U\subseteq V$. Let $x$ and $x'$ be independent with laws $\mu_{V,t}$ and $\mu_{U,t}$. There are an event $\mathcal G$ with $\PP(\mathcal G^c)\le m\Delta^Le^{-k}$ and an involution $(x,x')\mapsto(\hat x,\hat x')$ of $\mathcal G$ that preserves the probability of each pair, such that
\[
\hat x=x',\ \hat x'=x\ \text{ on }A\qquad\text{and}\qquad\hat x=x,\ \hat x'=x'\ \text{ on }A'.
\]
The set $A'$ may be empty, and then $\dist(A,A')=\infty$.
\end{lemma}

\begin{proof}
Let $\xi=x+x'$ and $T=\supp D\xi$. We join two sites of $T$ if their distance is at most $h$. Let $\mathcal G^c$ be the event that there is a path of $k$ distinct sites in $T$ that starts in $\bB_L(A)$. There are at most $m\Delta^L\Delta^{h(k-1)}$ sequences of $k$ distinct sites in $V$ that start in $\bB_L(A)$ and have steps of length at most $h$. All their sites are in $U$. By Lemma~\ref{lem:rare},
\[
\PP(\mathcal G^c)\le m\Delta^L\Delta^{h(k-1)}(2^{b+1}e^{-t})^k\le m\Delta^Le^{-k}.
\]

Suppose that $\mathcal G$ occurs. Let $P$ be a connected component of $T$ that contains a site $v_0\in\bB_L(A)$. A shortest path in $T$ from $v_0$ to another site of $P$ has distinct sites, and so it has fewer than $k$ of them. Hence $P\subseteq\bB_{hk}(v_0)$. Let $\cC$ be the union of all these components. Then
\begin{equation}\label{eq:C}
\cC\subseteq\bB_{L+hk}(A)\subseteq U.
\end{equation}
Let $y_P$ be equal to $D\xi$ on $P$ and $0$ elsewhere. It is supported in a ball of radius $hk\le r_n$. If a ball of radius $R$ meets $P$, then all sites of $T$ in this ball are in $P$, because their distances are at most $2R\le h$. So $y_P=D\xi$ on this ball. On all other balls of radius $R$ we have $y_P=0=D0$. By~(L1), $y_P\in\im D$. Summing over $P$ we get a configuration $z_0$ with $Dz_0=\mathbf 1_{\cC}D\xi$.

All sites of $T$ in $\bB_L(A)$ are in $\cC$, so $Dz_0=D\xi$ on $\bB_L(A)$. By~\eqref{eq:C} and $\dist(A,A')>2\lambda+hk$, the set $\cC$ does not meet $\bB_L(A')$, so $Dz_0=0$ there. Let $\eta=\xi+z_0$ on $\bB_\lambda(A)$ and $\eta=z_0$ elsewhere. The value of $D\eta$ at a site depends only on $\eta$ within distance $l$. So $D\eta=D\xi+Dz_0=0$ on $\bB_L(A)$. Since $\bB_\lambda(A')$ does not meet $\bB_\lambda(A)$, also $D\eta=Dz_0=0$ on $\bB_L(A')$. By~(L2) for the set $A\cup A'$ there is a $z_1\in\ker D$ with $z_1=\eta$ on $A\cup A'$. Then $z=z_0+z_1$ satisfies
\begin{equation}\label{eq:z}
Dz=\mathbf 1_{\cC}D\xi,\qquad z=\xi\ \text{ on }A,\qquad z=0\ \text{ on }A' .
\end{equation}
The event $\mathcal G$ and the set $\cC$ depend only on $\xi$, and we choose $z$ as a function of $\xi$. Let $(\hat x,\hat x')=(x+z,x'+z)$. This does not change $\xi$, so it is an involution of $\mathcal G$. By~\eqref{eq:z} it exchanges the values of $Dx$ and $Dx'$ at the sites of $\cC$ and does not change them elsewhere. By~\eqref{eq:C} the sites of $\cC$ are charged in both measures. So $|\supp Dx|+|U\cap\supp Dx'|$ does not change, and neither does the probability of the pair. The remaining claims are the last two parts of~\eqref{eq:z}.
\end{proof}

\begin{proof}[Proof of {\rm(b)}]
Let $f$ and $f'$ be observables on $A$ and $A'$, where $|A|,|A'|\le m$. If $x$ and $x'$ are independent with the law $\mu_{V,J}$, then
\begin{equation}\label{eq:cov}
\Cov(f,f')=\tfrac12\,\E\bigl[(f(x)-f(x'))(f'(x)-f'(x'))\bigr].
\end{equation}
Let $r=\dist(A,A')$. First let $r=\infty$. Let $E$ be the set of all sites that can be reached from $A$. The map $D$ acts separately on $E$ and on its complement. So exchanging $x$ and $x'$ on $E$ preserves the probability of each pair. It changes the sign of the first factor in~\eqref{eq:cov} and not the second factor, and the covariance is $0$.

Now let $r<\infty$. By~(L1), $r\le Kr_n$ if $n$ is large. If $r\ge2\lambda+1+hK$, let $k$ be the integer part of $(r-2\lambda-1)/(hK)$. Then $k\ge1$, $hk\le r/K\le r_n$ and $hk\le r-2\lambda-1$. We apply Lemma~\ref{lem:switch} with $U=V$ and $t=J$. The involution changes the sign of the product in~\eqref{eq:cov}, so $\mathcal G$ contributes $0$. With $c=1/(hK)$ we get
\[
|\Cov(f,f')|\le2\,\PP(\mathcal G^c)\le2m\Delta^Le^{-k}\le2m\Delta^L\,e^{1+c(2\lambda+1)}\,e^{-cr}.
\]
If $r<2\lambda+1+hK$, then $|\Cov(f,f')|\le2\le2e^{1+c(2\lambda+1)}e^{-cr}$. So~(b) holds with $C_m=2(m+1)\Delta^Le^{1+c(2\lambda+1)}$, and $c$ does not depend on $m$.
\end{proof}

\begin{proof}[Proof of {\rm(a)}, uniformly for $t\ge J$]
Let $u_1,\dots,u_m$ be words, and let $F$ be a function of the pattern and of $m$ spins with $|F|\le1$. Fix a site $v$, let $A=\{vu_1,\dots,vu_m\}$, and let $f(x)$ be the value of $F$ at the pattern at $v$ and the spins $x(vu_j)$. Let $k\ge1$ and $U=\bB_{L+hk}(A)$, and let $n$ be so large that $hk\le r_n$. Lemma~\ref{lem:switch} with $A'=\emptyset$ gives
\begin{equation}\label{eq:trunc}
\bigl|\E_{\mu_{V,t}}f-\E_{\mu_{U,t}}f\bigr|=\bigl|\E[f(x)-f(x')]\bigr|\le2m\Delta^Le^{-k},
\end{equation}
because the involution changes the sign of $f(x)-f(x')$. The number $|U\cap\supp Dx|$ depends only on the types in $U$ and on the spins in $\bB_l(U)$. So the pattern at $v$ for the list of all words $u_jw$, where $w$ has length at most $L+hk+l$, determines $\E_{\mu_{U,t}}f$. This expectation is a function $F_t^*$ of the pattern with $|F_t^*|\le1$, and the function does not depend on $v$, $n$ and $i$. We average over $v$. Since $X$ is matching, the averages of $F_t^*$ on the two sides differ by $o(1)$ as $n\to\infty$, uniformly in $t$ and $F$. With~\eqref{eq:trunc} on both sides, the averages of $\E_{\mu_{V,t}}f$ differ by at most $4m\Delta^Le^{-k}+o(1)$. Since $k$ is arbitrary, they differ by $o(1)$, uniformly in $F$ and in $t\ge J$. For $t=J$ this is~(a).
\end{proof}

\begin{proof}[Proof of {\rm(c)}]
Let $e_n^i(t)=|V_n|^{-1}\,\E_{\mu_{V,t}}|\supp D_n^ix|$. This is the probability that the rule is broken at a uniformly chosen site. Whether it is broken there is determined by the type of the site and the spins at the ends of $w_1,\dots,w_p$. So by the last proof
\begin{equation}\label{eq:energy}
\sup_{t\ge J}|e_n^0(t)-e_n^1(t)|\longrightarrow0\qquad(n\to\infty).
\end{equation}
Every element of $\im D_n^i$ has $2^{\dim\ker D_n^i}$ preimages. We sum over the image, keep only $y=0$ for a lower bound, and sum over all $y\in(\F^b)^{V_n}$ for an upper bound. This gives
\begin{equation}\label{eq:Z}
2^{\dim\ker D_n^i}\le Z_n^i(t)\le2^{\dim\ker D_n^i}\bigl(1+(2^b-1)e^{-t}\bigr)^{|V_n|}.
\end{equation}
Let $P_n(t)=|V_n|^{-1}(\log Z_n^0(t)-\log Z_n^1(t))$. By~\eqref{eq:Z}, $|P_n(t)-g_n(X)\log2|\le2^be^{-t}$. Moreover $P_n'(t)=e_n^1(t)-e_n^0(t)$. So for every fixed $t>J$ the mean value theorem and~\eqref{eq:energy} give $P_n(J)-P_n(t)\to0$, and hence $\limsup_n|P_n(J)-\kappa\log2|\le2^be^{-t}$. Letting $t\to\infty$ we get the first limit in~(c). By~\eqref{eq:gibbs}, $\Ent(\mu_n^i)=\log Z_n^i(J)+J\,|V_n|\,e_n^i(J)$. So the second limit follows from the first one and~\eqref{eq:energy}. This completes the proof of Theorem~\ref{thm:thermal}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:product}

We multiply the given system by four auxiliary systems, which do not depend on the side. In the product, small sets of broken rules can be repaired locally, whatever the given system is.

\subsection*{The auxiliary matrices}

\begin{lemma}\label{lem:graph}
For every integer $d\ge1$ there are a connected simple graph $\Gamma$ on a set $Q$ of $2^{5d+7}$ vertices, a coloring of its edges with $11$ colors in which edges with a common vertex have different colors, and a surjective linear map $H\colon\F^{Q\times\{0,1\}}\to\F^Q$ such that:
\begin{enumerate}
\item[(i)] any two vertices of $\Gamma$ have distance at most $10d+14$;
\item[(ii)] the matrix entry of $H$ in row $u$ and column $(v,j)$ is $0$ unless $u=v$ or $u$ and $v$ are adjacent;
\item[(iii)] if $T\subseteq Q$ is contained in a ball of radius $d$ or has at most $d+1$ elements, then $H$ is injective on the vectors that vanish outside $T\times\{0,1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $|Q|=2^{5d+7}$ and $Q=\{0,1,\dots,|Q|-1\}$. We join every $v>0$ to $\lfloor v/2\rfloor$. This is a tree with degrees at most $3$, and every vertex is joined to $0$ by a path of length at most $5d+7$. This gives~(i), also after edges are added. The next step is a standard greedy construction of graphs without short cycles. For $v=0,1,\dots,|Q|-1$, in this order, we add an edge from $v$ to a vertex $a(v)$ that has been chosen at most once before and has distance at least $2d+3$ from $v$ in the current graph. This is possible. Indeed, all degrees are at most $3+1+2=6$, so a ball of radius $2d+2$ has fewer than $2\cdot5^{2d+2}<2\cdot2^{5d+5}=\frac12|Q|$ vertices, and fewer than $\frac12|Q|$ vertices have been chosen twice before. Every cycle that a new edge closes has length at least $2d+4$. So all cycles of the final graph $\Gamma$ have length at least $2d+4$. Every edge meets at most $10$ others, so we can color the edges one after the other with $11$ colors.

Let $e_v$ be the standard basis of $\F^Q$. Let $H$ have the columns $e_0$ for $(0,0)$, $e_v+e_{\lfloor v/2\rfloor}$ for $(v,0)$ with $v>0$, and $e_v+e_{a(v)}$ for $(v,1)$. This gives~(ii). The columns $(v,0)$ form a triangular matrix with ones on the diagonal, so $H$ is surjective. Now let $x\ne0$ be in $\ker H$. The sum of all rows of $H$ has a one only in the column $(0,0)$, so this coordinate of $x$ is $0$. The other columns belong to different edges of $\Gamma$. The edges chosen by $x$ form a nonempty graph with even degrees, which contains a cycle. So $x$ has at least $2d+4$ nonzero coordinates. This proves~(iii) if $|T|\le d+1$. If $T\subseteq\bB_d(o)$, then the edges that belong to columns in $T\times\{0,1\}$ have both ends in $\bB_{d+1}(o)$. Suppose that there is a cycle in this ball. It has an edge that is not in a breadth-first spanning tree of the ball with root $o$. This edge and the tree paths from $o$ to its ends contain a cycle of length at most $2(d+1)+1$, a contradiction.
\end{proof}

\subsection*{The product}
Let $X$ be as in Theorem~\ref{thm:main}. We fix $n$ and a side $i$. Let $V=V_n$, $d=|V|$ and $M=D_n^i$, and take $\Gamma$, $Q$ and $H$ from Lemma~\ref{lem:graph} for this $d$. We consider five complexes with two terms, written as $K_j^0\to K_j^1$:
\[
\begin{aligned}
K_0&\colon\ (\F^a)^V\xrightarrow{\ M\ }(\F^b)^V,\\
K_1=K_2&\colon\ \F^{Q\times\{0,1\}}\xrightarrow{\ H\ }\F^Q,\qquad
K_3=K_4\colon\ \F^Q\xrightarrow{\ H\T\ }\F^{Q\times\{0,1\}} .
\end{aligned}
\]
Let $A_j\colon K_j^0\to K_j^1$ be these maps. Let $C=K_0\otimes K_1\otimes\dots\otimes K_4$, and let $C^e$ be the sum of the products $K_0^{e_0}\otimes\dots\otimes K_4^{e_4}$ with $e_0+\dots+e_4=e$. Let $\delta_j$ act as $A_j$ on the $j$th factor of the products with $e_j=0$, and as $0$ if $e_j=1$. The maps $\delta_0,\dots,\delta_4$ commute and have square $0$. So $\delta=\delta_0+\dots+\delta_4$ satisfies $\delta^2=0$ in characteristic two. We write $\delta^{(e)}$ for the restriction $C^e\to C^{e+1}$.

Every coordinate of $C^e$ belongs to a site $(v,q_1,\dots,q_4)\in V\times Q^4$. The number of coordinates per site does not depend on $n$. It is the coefficient of $t^e$ in $(a+bt)(2+t)^2(1+2t)^2$. In particular,
\begin{equation}\label{eq:slots}
C^2\text{ has }33a+20b\text{ and }C^3\text{ has }20a+33b\text{ coordinates per site.}
\end{equation}
We define $Y$. Its sites at the index $n$ are the elements of $V\times Q^4$. Its names are those in $S$, which act on the first coordinate, and for each $j\in\{1,\dots,4\}$ a set of $11$ names, which act on $q_j$. A color of the edges of $\Gamma$ acts on $Q$ by exchanging the ends of all edges of this color and fixing the other vertices. The parity rule of $Y$ is $\delta^{(2)}\colon C^2\to C^3$. It can be read off as in~\eqref{eq:D}, with the words $w_1,\dots,w_p$, the empty word and the $44$ words with one new letter. For this we let the type of $(v,q_1,\dots,q_4)$ consist of $\tau_n^i(v)$ and, for each $j$, of a table with the entries of $H$ and $H\T$ that link coordinates at $q_j$ to coordinates at $q_j$ and at its images under the $11$ colors. An entry for a color that fixes $q_j$ is recorded as $0$. The tables come from a finite set that does not depend on $n$, and they are the same on both sides. So $Y$ is a paired parity system.

As names act on single coordinates, distances in $V\times Q^4$ are the sums of the distances in the five factors. Distances in $Q$ are those of $\Gamma$. With $l\ge1$ as in Section~\ref{sec:thermal}, a nonzero matrix entry of any $\delta^{(e)}$ links coordinates at sites with distance at most $l$.

\subsection*{The difference of the dimensions}
The map $H$ is surjective, so $H\T$ is injective. The complexes $K_1$ and $K_2$ have cohomology only in degree $0$, and $K_3$ and $K_4$ only in degree $1$. In each case its dimension is $2|Q|-|Q|=|Q|$. By the K\"unneth formula over a field, the cohomology of $C$ vanishes in the degrees $0$ and $1$ and has dimension $|Q|^4\dim\ker M$ in degree $2$. So $\delta^{(0)}$ is injective, $\ker\delta^{(1)}=\im\delta^{(0)}$, and
\[
\dim\ker\delta^{(2)}=|Q|^4\dim\ker M+\rank\delta^{(1)}=|Q|^4\dim\ker M+\dim C^1-\dim C^0 .
\]
The dimensions of $C^0$ and $C^1$ are the same on both sides. We divide the difference of the two sides by $|V|\,|Q|^4$ and get $g_n(Y)=g_n(X)$ for every $n$. The number of sites is $|V|\,|Q|^4=|V|\,2^{20|V|+28}$, and it tends to infinity.

\subsection*{Matching}
Let a list of words in the names of $Y$ be given. By deleting the letters that act on other coordinates we get for each word one word for $V$ and four words for $Q$. The site reached in $V\times Q^4$ is given by the sites reached in the factors. So for fixed $q_1,\dots,q_4$ the pattern at $(v,q_1,\dots,q_4)$ is a function of the pattern of $X$ at $v$ for the list of projected words, and this function is the same on both sides. Hence for each choice of the $q_j$ the total variation distance for $Y$ is at most that for $X$. We average over the $q_j$ and conclude that $Y$ is matching.

\subsection*{Local fillings}
The support of an element of $C^e$ is the set of sites in $V\times Q^4$ that carry a nonzero coordinate. We use the same convention for the factors.

\begin{lemma}\label{lem:fill}
Let $T_0\subseteq V$ and $T_1,\dots,T_4\subseteq Q$, and let $T=T_0\times T_1\times\dots\times T_4$ and $T^+=T_0\times\bB_1(T_1)\times\dots\times\bB_1(T_4)$.
\begin{enumerate}
\item[(i)] Suppose that for $1\le j\le4$ the map $A_j$ is injective on the elements of $K_j^0$ with support in $T_j$. If $y\in C^3$ has support in $T$ and $\delta y=0$, then $y=\delta x$ for some $x\in C^2$ with support in $T^+$.
\item[(ii)] Suppose that for $1\le j\le4$ the map $A_j\T$ is injective on the elements of $K_j^1$ with support in $T_j$. If $f\in C^2$ has support in $T$ and $\delta\T f=0$, then $f=\delta\T u$ for some $u\in C^3$ with support in $T^+$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $1\le j\le4$ let $E_j\subseteq K_j^0$ be the space of elements with support in $T_j$. There is a linear map $K_j^1\to K_j^0$ with values in $E_j$ that is a left inverse of $A_j$ on $E_j$. Let $p_j$ be the map on $C$ that acts in this way on the $j$th factor of the products with $e_j=1$, and as $0$ if $e_j=0$. Since $p_j$ commutes with $\delta_i$ for $i\ne j$, the map
\[
\Pi_j=1+\delta p_j+p_j\delta=1+\delta_jp_j+p_j\delta_j
\]
acts only on the $j$th factor. It commutes with $\delta$ and preserves all degrees $e_0,\dots,e_4$. On products with $e_j=0$ it is $1+p_j\delta_j$, which vanishes on elements whose $j$th factor is in $E_j$. Let $y_0=y$ and $y_j=\Pi_jy_{j-1}$. Then $\delta y_j=0$ and $y_{j-1}=y_j+\delta p_jy_{j-1}$, so
\[
y=y_4+\delta x,\qquad x=\sum_{j=1}^4p_jy_{j-1}.
\]
In each component of $y$ we have $e_0+\dots+e_4=3$, so $e_j=0$ for some $j\ge1$. Since $\Pi_1,\dots,\Pi_4$ act on different factors, the component is mapped to $0$ by $\Pi_4\Pi_3\Pi_2\Pi_1$. Hence $y_4=0$. The map $p_j$ has values with support in $T_j$ in the $j$th factor, and $\delta_j$ enlarges supports there by at most one step. So the support of $x$ is in $T^+$.

(ii) The same proof works for the transposed maps, with the degrees $0$ and $1$ of all factors exchanged. The last step uses that in each component of $f$ we have $e_0+\dots+e_4=2$ and $e_0\le1$, so $e_j=1$ for some $j\ge1$.
\end{proof}

This is a variant of the argument of Yin, Li, Khemani and Rakovszky~\cite[proof of Proposition~6.13]{YLKR26}, who prove low-temperature stability of quantum codes. They restrict a product of four codes to the projections of a small set and use the K\"unneth formula. After that proposition they also consider the four factors $h,h,h\T,h\T$ with a matrix $h$ of full row rank, which is the arrangement of $K_1,\dots,K_4$ here. In the present proof there is a fifth factor $K_0$, about which nothing is assumed.

\subsection*{Condition {\rm(L1)}}
We show that (L1) holds with $R=l$, $K=96$ and $r_n=d=|V_n|$. Two sites of $Y$ at finite distance have distance at most $(d-1)+4(10d+14)\le96d$ by Lemma~\ref{lem:graph}(i). Let $y\in C^3$ be supported in a ball of radius $d$, and suppose that for every site there is an $x$ with $\delta^{(2)}x=y$ on the ball of radius $l$ around it. The value of $\delta y$ at a site depends only on $y$ in this ball, so it is equal to the value of $\delta\delta x=0$. Hence $\delta y=0$. Let $T_0=V$, and for $j\ge1$ let $T_j$ be the projection of $\supp y$ to the $j$th factor $Q$. It is contained in a ball of radius $d$. So $A_1=A_2=H$ is injective on the elements with support in $T_1$ and $T_2$, by Lemma~\ref{lem:graph}(iii), and $A_3=A_4=H\T$ is injective. Lemma~\ref{lem:fill}(i) gives $y\in\im\delta^{(2)}$.

\subsection*{Condition {\rm(L2)}}
Let $m\ge1$. We show that (L2) holds with $L=8lm+4$ for all $n$ with $|V_n|\ge m$. Let $A$ be a set of at most $m$ sites, and let $x\in C^2$ with $\delta^{(2)}x=0$ on $\bB_L(A)$. Suppose that no element of $\ker\delta^{(2)}$ agrees with $x$ on $A$. Then there is a linear functional of the coordinates at the sites of $A$ that vanishes on $\ker\delta^{(2)}$ and has the value $1$ at $x$. We write it as $\ip f\cdot$ with $f\in C^2$ supported in $A$. We claim that
\begin{equation}\label{eq:dualfill}
f=\delta\T u\quad\text{for some }u\in C^3\text{ with support in }\bB_L(A).
\end{equation}
This gives the contradiction $1=\ip fx=\ip u{\delta^{(2)}x}=0$.

To prove~\eqref{eq:dualfill}, note that $f$ is orthogonal to $\ker\delta^{(2)}$. So $f$ is in the image of $\delta\T\colon C^3\to C^2$, and $\delta\T f=0$. We join two sites of $\supp f$ if their distance is at most $2l$. Let $P$ be a connected component, and let $f_P$ be equal to $f$ on $P$ and $0$ elsewhere. The value of $\delta\T f$ at a site depends only on $f$ at distance at most $l$ from it, and there $\supp f$ meets at most one component. So $\delta\T f_P=0$. Let $T_0,\dots,T_4$ be the projections of $P$ to the factors. They have at most $m$ elements, and $m\le d$. So $A_3\T=A_4\T=H$ is injective on the elements with support in $T_3$ and $T_4$, by Lemma~\ref{lem:graph}(iii), and $A_1\T=A_2\T=H\T$ is injective. By Lemma~\ref{lem:fill}(ii), $f_P=\delta\T u_P$ with $\supp u_P\subseteq T^+$. Let $(v,q_1,\dots,q_4)\in T^+$. There is a site $(v,q_1',\dots,q_4')\in P$. Any two sites of $P$ have distance at most $2lm$, so $q_j$ and $q_j'$ have distance at most $2lm+1$. Hence $\supp u_P\subseteq\bB_{8lm+4}(P)$, and $u=\sum_Pu_P$ is as in~\eqref{eq:dualfill}. For $m=0$ there is nothing to show.

\subsection*{Conclusion}
The system $Y$ is matching, its number of sites tends to infinity, and it satisfies $g_n(Y)=g_n(X)\to\kappa$, (L1) and~(L2). Theorem~\ref{thm:thermal} for $Y$ gives a number $J>0$ with (a), (b) and~(c). This proves Theorem~\ref{thm:main}. The condition $\kappa>0$ was not used. It only makes the limits in~(c) positive.\qed

\section{Proof of Proposition~\ref{prop:input}}\label{sec:input}

We leave out finitely many terms of the sequences and assume that for every $n$ the two graphs are nonempty and have different ranks. The graphs $G_n^0$ and $G_n^1$ are then different, while the two sides of a paired parity system have the same permutations. We therefore put both graphs into both sides and let the types say which one is active. First we color the edges in a way that keeps the local statistics equal.

Let $G$ be a finite simple graph of maximum degree at most three, and let $\prec$ be a total order of its edge set $E(G)$. We go through the edges in this order and give each edge the smallest color in $\{1,\dots,5\}$ that no earlier edge with a common vertex has. This is possible because each edge meets at most four others. Let $\sigma_j$ be the involution of the vertices that exchanges the ends of every edge of color $j$ and fixes the other vertices. Let $\hat G$ be the disjoint union of copies of $G$ with these involutions, one copy for each of the $|E(G)|!$ orders. To choose a uniform vertex of $\hat G$ is to choose a uniform vertex $v$ of $G$ and, independently, a uniform order.

\emph{Claim.} For every $r$ the laws of the edge-colored rooted balls of radius $r$ in $\hat G_n^0$ and $\hat G_n^1$, at a uniform vertex, have a total variation distance that tends to $0$.

To see this, let $s\ge1$. The color of an edge $e$ depends only on those edges that can be reached from $e$ by a chain $e\succ e_1\succ e_2\succ\cdots$ in which consecutive edges have a common vertex. There are at most $4^s$ sequences $e,e_1,\dots,e_s$ of different edges in which consecutive edges have a common vertex, and each of them is decreasing with probability $1/(s+1)!$. So with probability at least $1-4^s/(s+1)!$ all chains from $e$ have fewer than $s$ steps. The number of edges in a ball of radius $r$ is at most $3^{r+2}$. Hence, up to an event of probability at most $3^{r+2}4^s/(s+1)!$, the coloring of the ball of radius $r$ does not change if we color only the ball of radius $r+s$, with the order restricted to its edges. This restricted order is uniform. So up to this error, the law in question is the law that we get by choosing a random uncolored rooted ball of radius $r+s$ of $G$, ordering its edges uniformly and coloring them. By assumption the laws of the uncolored balls have the same limit for $G_n^0$ and $G_n^1$. We let $n\to\infty$ and then $s\to\infty$.

Now we define $X$. Let $N=|V(G_n^i)|$ and $E_i=|E(G_n^i)|$. Let $V_n$ be the disjoint union of a part $V_n(0)$, which consists of $E_1!$ copies of $\hat G_n^0$, and a part $V_n(1)$, which consists of $E_0!$ copies of $\hat G_n^1$. Both parts have $N\,E_0!\,E_1!$ sites. There are five names, which act by $\sigma_1,\dots,\sigma_5$. The type of a site $v$ consists of the set $c(v)$ of colors $j$ with $\sigma_jv\ne v$ and of a mark ``active'' or ``inactive''. On side $i$ the sites in $V_n(i)$ are active and the others are inactive. Let $a=b=1$ and
\[
(D_n^ix)(v)=\sum_{j\in c(v)}x(\sigma_jv)\ \text{ if $v$ is active,}\qquad(D_n^ix)(v)=x(v)\ \text{ if $v$ is inactive.}
\]
This has the form~\eqref{eq:D}. On $V_n(i)$ the map $D_n^i$ is the direct sum of $E_0!\,E_1!$ copies of $\Adj(G_n^i)$, and on the other part it is the identity. So
\[
g_n(X)=\frac{E_0!\,E_1!\,\bigl(\rank\Adj(G_n^1)-\rank\Adj(G_n^0)\bigr)}{2N\,E_0!\,E_1!}\longrightarrow\frac{a_1-a_0}2 .
\]
Finally, on each side a uniform site is active with probability $\frac12$. The pattern at a site for a fixed list of words is determined by its mark and by an edge-colored ball around it, whose radius depends only on the words. On side $0$ an active site is uniform in copies of $\hat G_n^0$ and an inactive one in copies of $\hat G_n^1$. On side $1$ it is the other way round. So $X$ is matching by the claim. This proves Proposition~\ref{prop:input}.\qed

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
{\sloppy Theorems~\ref{thm:main} and~\ref{thm:thermal} and Proposition~\ref{prop:input} have been proved formally in Lean~4 (version 4.35.0) with Mathlib. The formal statements are called \texttt{hidden\_entropy} (Theorem~\ref{thm:main}) and \texttt{thermal\_of\_local} (Theorem~\ref{thm:thermal}), in the namespace \texttt{HiddenDisorder}, and \texttt{input} (Proposition~\ref{prop:input}), in the namespace \texttt{DisorderInput}. The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The formal statements have the same hypotheses and conclusions as the theorems here, with these differences in form. The sides $0$ and $1$ are called \texttt{false} and \texttt{true}. Closeness in total variation is expressed by the expectations of all test functions with values in $[-1,1]$. Instead of $\dist(A,A')$, the bound in~(b) contains an arbitrary lower bound for the lengths of all words that lead from $A$ to $A'$, which also gives covariance $0$ if there are none. In \texttt{hidden\_entropy} the existence of the input with $\kappa>0$ is a hypothesis, as in Theorem~\ref{thm:main}. In \texttt{input} the two graphs of each pair have the same vertex set. The common local limit is expressed without the limit: for all large $n$ and $m$, the roots of $G_n^0$ and $G_m^1$, repeated so that there are equally many, can be paired such that all but a small fraction of the pairs have isomorphic balls of radius $r$.\par}

The formal proofs of Theorems~\ref{thm:main} and~\ref{thm:thermal} follow the same plan. They differ in details: they use another value of $J$, multiplication by the four auxiliary factors one after the other instead of all at once, a different argument for~(L2), and edge colorings with $29$ colors. The formal proof of Proposition~\ref{prop:input} uses a different construction. It averages over all permutations of the vertices instead of all orders of the edges. The involutions are named by pairs of numbers that the two ends of an edge give to each other instead of five colors, there are two copies of every site, and the rule at an inactive site is zero. So the edge coloring and the claim in Section~\ref{sec:input} have not been formalized. The lemmas of this paper are steps of the proofs, and the formal proofs contain their own versions of the steps that they need. The following have not been formalized either: the results of~\cite{Yos26} and~\cite{LLHL26}, the values of the constants, the number of sites of $Y$, and~\eqref{eq:slots}. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/3d051e6429feae5527e5af64ec1eb649eadf7c0f}{\texttt{3d051e6429fe}}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was shown summaries of recent preprints and was asked where one of them meets an old question in another field. Starting from~\cite{Bla26}, it asked this question.
\item In separate sessions GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question and then checked each other's results. Claude Opus 5.6 found the conversion of a difference of dimensions into a difference of entropies, with the product with four auxiliary factors and the exchange between two independent samples. GPT-6.3 Astra found and repaired a gap where that proof compares systems of different sizes.
\item GPT-6.3 Astra wrote the formal statement and a detailed proof for it, and GPT-6.2 Sol (OpenAI) criticized the statement. In separate sessions GPT-6.3 Astra and Claude Opus 5.6 compared the statement with the claims. GPT-6.3 Astra wrote the Lean proof.
\item Both GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, on the question and again on the results.
\item Claude Opus 5.6 wrote the text of this paper, and GPT-6.3 Astra checked the drafts.
\item For version 2, Claude Opus 5.6 reviewed version 1. GPT-6.3 Astra wrote the formal statement of Proposition~\ref{prop:input} and the Lean proof of it, and GPT-6.2 Sol criticized the statement. Claude Opus 5.6 wrote the changes, and separate sessions of GPT-6.3 Astra and Claude Opus 5.6 checked them.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:main} or Theorem~\ref{thm:thermal} in searches through December 31, 2026, but those searches were not exhaustive. Lemmas~\ref{lem:switch} and~\ref{lem:fill} are close to arguments in~\cite{YLKR26}, and the difference in the numbers of solutions comes from~\cite{Yos26}, as said above. We know \cite{Weg71} only from its bibliographic record and from~\cite{Weg14}, and we have read only the parts of the longer references that we cite. We could not read the older literature on low-temperature expansions for lattice systems with many ground states, for example by Slawny and by Gruber, Hintermann and Merlini, and it may contain related results.


\begin{thebibliography}{99}

\bibitem{ABL22} D. Airey, L. Bowen and Y. F. Lin, \emph{A topological dynamical system with two different positive sofic entropies}, Trans. Amer. Math. Soc. Ser. B \textbf{9} (2022), 35--98. \href{https://doi.org/10.1090/btran/101}{doi:10.1090/btran/101}.

\bibitem{AP18} T. Austin and M. Podder, \emph{Gibbs measures over locally tree-like graphs and percolative entropy over infinite regular trees}, J. Stat. Phys. \textbf{170} (2018), no.~5, 932--951. \href{https://doi.org/10.1007/s10955-018-1959-3}{doi:10.1007/s10955-018-1959-3}. We refer to the version \href{https://arxiv.org/abs/1705.03589v2}{arXiv:1705.03589v2}.

\bibitem{Bla26} L. Blanchi, \emph{The range of sofic measure entropy}, preprint, December 18, 2026. \href{https://hexagonmath.org/2612.03763v1}{hexagon:2612.03763v1}.

\bibitem{BCKL13} C. Borgs, J. Chayes, J. Kahn and L. Lov\'asz, \emph{Left and right convergence of graphs with bounded degree}, Random Structures Algorithms \textbf{42} (2013), no.~1, 1--28. \href{https://doi.org/10.1002/rsa.20414}{doi:10.1002/rsa.20414}. We refer to the version \href{https://arxiv.org/abs/1002.0115}{arXiv:1002.0115}.

\bibitem{Bri21} R. Brice\~no, \emph{Kieffer--Pinsker type formulas for Gibbs measures on sofic groups}, preprint, 2021. \href{https://arxiv.org/abs/2108.06053}{arXiv:2108.06053}.

\bibitem{GS84} R. I. Grigorchuk and A. M. Stepin, \emph{Gibbs states on countable groups}, Teor. Veroyatnost. i Primenen. \textbf{29} (1984), no.~2, 351--354 (Russian). English translation: Theory Probab. Appl. \textbf{29} (1985), no.~2, 359--362. \href{https://doi.org/10.1137/1129045}{doi:10.1137/1129045}.

\bibitem{JDKP19} Y. Jiang, I. Dumer, A. A. Kovalev and L. P. Pryadko, \emph{Duality and free energy analyticity bounds for few-body Ising models with extensive homology rank}, J. Math. Phys. \textbf{60} (2019), no.~8, 083302. \href{https://doi.org/10.1063/1.5039735}{doi:10.1063/1.5039735}. We refer to the version \href{https://arxiv.org/abs/1805.00644v2}{arXiv:1805.00644v2}.

\bibitem{LLHL26} Y. Li, Z. Li, Z. Han and Z.-W. Liu, \emph{Parallelizable and addressable transversal non-Clifford gates on good quantum LDPC codes}, preprint, 2026. \href{https://arxiv.org/abs/2609.26691v3}{arXiv:2609.26691v3}.

\bibitem{MR26} A. Montanari and M. Ren, \emph{Free energy of Ising models under a spectral condition}, preprint, 2026. \href{https://arxiv.org/abs/2608.06500}{arXiv:2608.06500}.

\bibitem{Shr25} C. Shriver, \emph{Equilibrium and nonequilibrium Gibbs states on sofic groups}, Nonlinearity \textbf{38} (2025), no.~3, 035023. \href{https://doi.org/10.1088/1361-6544/adb236}{doi:10.1088/1361-6544/adb236}. The page numbers refer to \href{https://arxiv.org/abs/2305.11803v2}{arXiv:2305.11803v2}.

\bibitem{Weg71} F. J. Wegner, \emph{Duality in generalized Ising models and phase transitions without local order parameters}, J. Math. Phys. \textbf{12} (1971), no.~10, 2259--2272. \href{https://doi.org/10.1063/1.1665530}{doi:10.1063/1.1665530}.

\bibitem{Weg14} F. J. Wegner, \emph{Duality in generalized Ising models}, preprint, 2014. \href{https://arxiv.org/abs/1411.5815}{arXiv:1411.5815}.

\bibitem{YLKR26} C. Yin, Y. Li, V. Khemani and T. Rakovszky, \emph{Provably stable quantum thermal phases of matter}, preprint, 2026. \href{https://arxiv.org/abs/2612.17294v1}{arXiv:2612.17294v1}.

\bibitem{Yos26} Y. Yoshida, \emph{Local graph limits do not determine normalized adjacency rank over $\mathbb F_2$}, preprint, November 25, 2026. \href{https://hexagonmath.org/2611.01037v1}{hexagon:2611.01037v1}.

\end{thebibliography}
\end{document}